\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,booktabs}
\usepackage[margin=30mm,top=27mm,bottom=28mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,pdfauthor={Maciej Gałązka and Mateusz Michałek},
 pdftitle={Singularities of the smoothable component of the Hilbert scheme of points}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{main}{Main Theorem}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}
\newcommand{\nn}{\mathfrak n}
\newcommand{\aaA}{\mathfrak a}
\newcommand{\D}{\mathcal D}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\HH}{H}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\depth}{depth}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Id}{Id}
\title{Singularities of the smoothable component\\of the Hilbert scheme of points}
\author{Maciej Ga{\l}\k{a}zka, Mateusz Micha{\l}ek}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We give a monomial ideal of colength seventeen in six variables at which the smoothable component
of the Hilbert scheme of points is neither normal nor Cohen--Macaulay. We obtain it by
specializing a homogeneous ideal for which we determine the completed local ring. This ring has
dimension $102$ and depth $87$. We also prove nonnormality for sufficiently many points in every
ambient dimension at least three.
\end{abstract}


\section{Introduction}

In this article we study the smoothable component $\HH_{d,N}$ of the Hilbert scheme
$\Hilb_d(\CC^N)$. By definition, $\HH_{d,N}$ is the closure of the locus of $d$ distinct points,
with its reduced structure. It is an irreducible component of dimension $dN$. The geometry of the
other components can be quite intricate: see Jelisiejew \cite{JelElementary} for the construction of
new elementary components and Farkas, Pandharipande and Sammartano \cite{FPS} for irrational
components. For a survey of open problems we refer to \cite{JelOpen}.

Haiman conjectured that the isospectral Hilbert scheme over $\HH_{d,N}$ is normal and
Cohen--Macaulay \cite[Conjecture~5.2.1]{Haiman}. As he observed just after the conjecture, both
properties would follow for $\HH_{d,N}$ by taking the quotient by the symmetric group. We show
that both can fail at the same point.

Very explicitly, let $I_0\subset\CC[x_1,\ldots,x_6]$ be the monomial ideal for which the following
monomials form a basis of the quotient
\[
 1,\quad x_1,\ldots,x_6,\quad x_1x_j\ (1\leq j\leq6),\quad
 x_2x_j\ (2\leq j\leq5).
\]
In particular $I_0$ contains all cubics. Denote the corresponding point of the Hilbert scheme by $P_0$.

\begin{main}
The point $P_0$ belongs to $\HH_{17,6}$. The local ring of $\HH_{17,6}$ at $P_0$ is neither normal
nor Cohen--Macaulay. Its dimension is $102$ and its depth is at most $87$.
\end{main}

The square of the maximal ideal $(x_1,\ldots,x_{16})$ gives another such point on $\HH_{17,16}$.
More generally we obtain the following result.

\begin{theorem}\label{thm:ranges}
The smoothable component $\HH_{d,N}$ has the following properties.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
& $N=3$ & $N=4,5$ & $N\geq6$\\
\midrule
It is not normal & $d\geq96$ & $d\geq20$ & $d\geq17$\\
It fails Serre's condition $R_1$ & $d\geq300$ & $d\geq20$ & $d\geq20$\\
It fails Serre's condition $S_2$ & --- & $d\geq21$ & $d\geq17$\\
\bottomrule
\end{tabular}
\end{center}
In particular $\HH_{d,N}$ is not Cohen--Macaulay in the ranges of the last row. For $d\geq17$ the
point of $\HH_{d,d-1}$ given by $(x_1,\ldots,x_{d-1})^2$ is nonnormal and the difference between
dimension and depth there is at least $15\lfloor d/17\rfloor$.
\end{theorem}

Let us explain the proof of the Main Theorem. We first find another point $P$ of $\HH_{17,6}$
given by a homogeneous ideal with Hilbert function $(1,6,10)$. We prove that
\begin{equation}\label{eq:first}
 \widehat{\OO}_{\HH_{17,6},P}\simeq
 \CC[[z_1,\ldots,z_{101},t^2,tz_1,\ldots,tz_{16}]]
 \subset \CC[[z_1,\ldots,z_{101},t]].
\end{equation}
The element $t=(tz_1)/z_1$ is integral and does not belong to the ring. Further, putting
$D=\CC[[z_1,\ldots,z_{101},t^2]]$, we can write the ring as
\[
 D\oplus t(z_1,\ldots,z_{16})D .
\]
The second summand has depth $87$. Thus the depth at $P$ is exactly $87$. Finally, $P_0$ is a
limit of points in the $\GL(6)$-orbit of $P$. This explains the inequality in the Main Theorem.

How do we find $P$? Start with seventeen points in $\CC^6$ for which the evaluation matrix $B$
of the above basis is invertible. Multiply their coordinates by a common scalar and let it tend
to zero. The limit is determined by the highest degree parts of the
eleven independent equations of degree at most two vanishing on the points. Translating or
rescaling the points does not change the limit. We look for a configuration admitting one more
infinitesimal motion which preserves it.

How can we be sure that no other configuration gives the same limit? This is the main difficulty
in the proof. Computing the first two derivatives of the limit map at our configuration gives a
point of length two in the fibre, but says nothing about the rest of the fibre. We use the linear
syzygies among the eleven quadrics. After removing translations, the linear equations they give
leave only two parameters. One quadratic relation between these parameters then suffices to
determine the whole fibre and, as we will see, the completed local ring at $P$.

The only computer calculations in the proof of the Main Theorem are elementary linear algebra for
seventeen points over $\FF_3$. We give the points and the calculation in Section~\ref{sec:data}.

\subsection*{Related results}
For small lengths on threefolds, positive results are known. Katz
\cite[Theorem~1.6(3)]{Katz} described the singularity of $\Hilb_4(\CC^3)$ as the product of
$\CC^3$ and the affine cone over the Grassmannian $\operatorname{Gr}(2,6)$.
In particular, it is Cohen--Macaulay. Hu \cite[Theorem~1.6]{Hu} proved that the Hilbert schemes
of at most seven points on a smooth quasi-projective threefold are normal and Gorenstein,
hence Cohen--Macaulay. In higher ambient dimension we have shown in \cite{GM} that $\HH_{10,9}$ is not Gorenstein.

The first and last rows of Theorem~\ref{thm:ranges} also give counterexamples to normality and
Cohen--Macaulayness, respectively, for the isospectral Hilbert scheme. Indeed, normality passes
to the invariant ring. A system of parameters downstairs is one at each point above it by
finiteness and equality of dimensions. If regular upstairs it is regular downstairs, since
averaging splits the inclusion of invariants even after quotienting by any initial subsequence.

Ercan \cite[Theorem~A]{Ercan} proved that the isospectral Hilbert scheme need not be normal. This
leaves open the question of normality of the smoothable component, since a finite quotient of a
nonnormal variety can be normal. It is thus important for us to work with \emph{unordered}
configurations. We use the limit map studied in \cite[Section~3]{EV} and \cite[Sections~5
and~6]{Ercan}. In particular we show that a general $15$-dimensional space of cubics in four
variables comes from at least two unordered configurations of twenty points, up to translation and
rescaling. This answers the question of uniqueness in \cite[Problem~1.2]{Ercan} in this case. For
results on smoothness and linkage in three variables we refer to \cite{JRS}.

Lee \cite{Lee} claimed that $\HH_{9,8}$ is not Cohen--Macaulay. In Appendix~\ref{sec:lee} we
explain why the determinants used in the proof cannot be minimal generators. Our results leave
open the Cohen--Macaulay question for $(d,N)=(9,8)$; for $N=3$ we obtain nonnormality but do not
settle Cohen--Macaulayness for lengths beyond the positive cases discussed above.

\section*{Acknowledgements}
We thank Joachim Jelisiejew and Alessio Sammartano for drawing our attention to the gap in the
proof of \cite{Lee} and for many interesting discussions. While working on this project, we used Astra to find the configurations, develop and check the
arguments and draft this article.
Mateusz Micha{\l}ek was funded by the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) -- project number 580118961.

\section{An affine neighbourhood of the homogeneous ideal}\label{sec:chart}

Put $A=\CC[x_1,\ldots,x_N]$ and $\mm=(x_1,\ldots,x_N)$. We denote by $A_i$ the vector space of
forms of degree $i$ and put $A_{<s}=\bigoplus_{i<s}A_i$. Fix $s\geq2$ and write
\[
 a=\dim A_{<s}=\binom{N+s-1}{N},\quad
 b=\dim A_s=\binom{N+s-1}{N-1},\quad d=a+r,\quad 0<r<b.
\]
Choose $r$ monomials of degree $s$. Together with all monomials of smaller degree they form a set
$W$ of cardinality $d$. Let $\D$ be the set of the remaining monomials of degree $s$. In the Main
Theorem $s=2$, $r=10$ and $W$ is the basis of $\CC[x_1,\ldots,x_6]/I_0$ given in the introduction.

\subsection{Local charts of the Hilbert scheme}
We start by recalling the description of the affine open subset $\Spec R_{\rm univ}$ of
$\Hilb_d(\CC^N)$ on which $W$ is a basis of the quotient algebra, cf.\ \cite[Tag~0B99]{Stacks}.
For each monomial $q\notin W$ of the form $x_i u$ with $u\in W$, write
\begin{equation}\label{eq:reduction}
 q=\sum_{v\in W}c_q^v v\quad\text{in the quotient algebra.}
\end{equation}
The $c_q^v$ determine the matrices $M_i$ of multiplication by the variables $x_i$. If $q$ occurs
in several matrices we use the same coefficients each time. The equations of the chart say that
the $M_i$ commute. Conversely, commuting matrices give a module over $A$ generated by the basis
vector corresponding to $1$, as every divisor of a monomial in $W$ is in $W$. This gives the
required quotient, also in families.

Under the action of $t\in\CC^*$ rescaling all coordinates on $\CC^N$, the coefficient $c_q^v$ is
multiplied by $t^{\deg q-\deg v}$. All these exponents are nonnegative. They are zero precisely
when $q\in\D$ and $v\in W\cap A_s$. Write $y=(y_q^v)$ for the matrix of these coefficients. Thus
the limit at $t=0$ is the homogeneous ideal
\begin{equation}\label{eq:limit}
 I_y=(w_q\mid q\in\D)+\mm^{s+1},\qquad
 w_q=q-\sum_{v\in W\cap A_s}y_q^v v .
\end{equation}
Indeed, at $t=0$ the multiplication matrices still commute, and multiplication of any degree-$s$
basis monomial by a variable is zero.

Translating the subscheme preserves the chart and the matrix $y$, since translating a monomial
changes it only by terms of smaller degree. Translation by $(b_1,\ldots,b_N)$ increases $\tr M_i$
by $db_i$. Thus the chart is a product of $\CC^N$ and the closed subset given by
\[
 \tr M_1=\cdots=\tr M_N=0.
\]
We call the latter the centered chart and denote its coordinate ring by $\mathcal R$. To center a
subscheme we translate it by $-\frac1d(\tr M_1,\ldots,\tr M_N)$. This product description
restricts to the smoothable component.

Denote the centered chart on $\HH_{d,N}$ by $X=\Spec R$. It is integral. By the above description
$R$ is a nonnegatively graded ring and $R_0$ is generated by the entries of $y$. Put $Y=\Spec
R_0\subset\CC^k$, where $k=r(b-r)$. We have morphisms
\[
 X\xrightarrow{\rho} Y\xrightarrow{\sigma}X,\qquad
 \rho([I])=y,\qquad\sigma(y)=[I_y],\qquad \rho\sigma=\Id_Y.
\]
The section is given by setting all coefficients of positive degree equal to zero. It takes values
in $X$ since the smoothable component is closed in the Hilbert scheme.

\subsection{Configurations of points}
For $\xi=(\xi_1,\ldots,\xi_d)\in(\CC^N)^d$ let $B,E$ be the evaluation matrices of
$W,\D$, respectively. Each point gives one row and we order the columns by degree. The open set
$\det B\ne0$ is nonempty since point evaluations span $\langle W\rangle^*$. On it the
coefficients of \eqref{eq:reduction} for $q\in\D$ form the matrix $B^{-1}E$. Thus our limit map is
\begin{equation}\label{eq:f}
 f(\xi)=\text{the last $r$ rows of } B^{-1}E .
\end{equation}
We remove translation and common rescaling by imposing
\begin{equation}\label{eq:slice}
 \xi_1=0,\qquad \xi_{2,1}=1.
\end{equation}
The slice has dimension $m=dN-N-1$. Its image is dense in $Y$ by density of distinct points
and invariance of $f$. Put $c=k-m$. In our examples $c\geq0$.

\begin{example}
For $d=17$ and $N=6$ we have eleven quadrics $w_q$, each with ten coefficients.
Thus $f$ maps an open subset of $\CC^{95}$ to $\CC^{110}$ and $c=15$.
\end{example}

We now replace \eqref{eq:slice} by a slice on the Hilbert scheme itself.
\begin{lemma}\label{lem:slice}
Suppose $\lambda\in R_1$ is nonzero at the centered configuration.
Rescale it to obtain a point $z$ with $\lambda(z)=1$. Then $Z=\Spec R/(\lambda-1)$
is integral and smooth of dimension $m$ at $z$. The maps $Z\to Y\subset\CC^k$ at $z$
and $f$ at $\xi$ agree after identifying the completed local rings of their sources.
\end{lemma}
\begin{proof}
Keeping the ordering, subtract the mean of the points and divide by the resulting value of
$\lambda$. This identifies open subsets of the two slices. For the inverse, translate the first
point to zero and divide by the first coordinate of the second point. Both operations preserve
$f$. Forgetting the ordering of distinct points is \'etale, also on the slice by base change,
so it induces an isomorphism of completed local rings at complex points.

Finally $X_{\lambda\ne0}\simeq Z\times\CC^*$ by rescaling, hence $Z$ is integral.
\end{proof}

If $Z\to Y$ is generically finite we denote its degree by $h_{d,N}$. It counts the unordered
configurations with a given general limit, up to translation and rescaling. Indeed, on the
centered distinct-point locus, which has dimension $m+1$, the vanishing locus of $\lambda$
has dimension at most $m$ since $\lambda$ is not identically zero there. Its scalar orbits
are one-dimensional, so its image in $Y$ has dimension at most $m-1$. Every remaining orbit
meets $Z$ exactly once. The general fibre of $Z\to Y$ avoids the locus of nonreduced schemes,
as this is a proper closed subset of the integral variety $Z$.
\section{An infinitesimal motion preserving the limit}

We start with a lemma on maps between affine spaces. Keep in mind the example
$(u,t)\mapsto(u,t^2,ut)$. The fibre over the origin is a single point of length two.

\begin{lemma}\label{lem:form}
Let $f$ be a regular map from a neighbourhood of $\xi\in\CC^m$ to $\CC^{m+c}$. Put $J=df_\xi$.
Suppose $\ker J$ is generated by a nonzero vector $v$ and that the map
\begin{equation}\label{eq:mixed}
 L\colon \CC^m\longrightarrow \CC^{m+c}/\im J,\qquad
 u\longmapsto d^2f_\xi(v,u)\bmod\im J
\end{equation}
is surjective and satisfies $L(v)\ne0$. Then in suitable formal coordinates at $\xi$ and $f(\xi)$ the map is
\begin{equation}\label{eq:form}
  (u_1,\ldots,u_{m-1},t)\longmapsto
  (u_1,\ldots,u_{m-1},t^2,tu_1,\ldots,tu_c).
\end{equation}
In particular the local ring of the fibre at $\xi$ has length two.
\end{lemma}
\begin{proof}
Translate both points to zero. Choose $m-1$ components of $f$ with independent differentials and
take them as the first $m-1$ coordinates $u$ on the source. Complete them by a coordinate $t$ such
that $\partial_t$ at zero is $v$. Subtracting linear combinations of $u$ from the remaining
components we can write
\[
 f=(u,g_0,\ldots,g_c),\qquad dg_i(0)=0.
\]
The hypotheses on $L$ are invariant under changes of coordinates. Indeed, the extra terms in the
chain rule for a change of source coordinates belong to $\im J$, and those for a change of target
coordinates vanish since $Jv=0$. Thus the linear forms $d(\partial_t g_i)(0)$ are independent. We
may choose $g_0$ with $\partial_t^2 g_0(0)\ne0$.

We make $g_0$ equal to $t^2$. Solve $\partial_tg_0(u,a(u))=0$ by the formal implicit function
theorem. Replace $t$ by $a(u)+t$ and subtract $g_0(u,a(u))$ from this component in the target. We
obtain $t^2$ times a unit. Absorb a square root of the unit into $t$.

Every remaining component now has a unique expression
\[
 g_i=\alpha_i(u,t^2)+t\beta_i(u,t^2),\qquad 1\leq i\leq c.
\]
Subtract the first summand in the target. We have $\beta_i(0,0)=0$, and the $c$ linear forms
$d_u\beta_i(0,0)$ are independent. Indeed, together with $2\,dt$ these are the rows representing
$L$ in the new coordinates. Consequently, keeping $w=t^2$ fixed, we may use the $\beta_i(u,w)$ as
the first $c$ coordinates among the $u$'s. Make this change in the target and the corresponding
change in the source, substituting $w=t^2$. This gives \eqref{eq:form}. The completed local ring
of the fibre is $\CC[[t]]/(t^2)$, proving the last assertion.
\end{proof}

We apply the lemma to \eqref{eq:f} on the slice \eqref{eq:slice}. In the notation of
Lemma~\ref{lem:slice} put $y=f(\xi)$ and $P=\sigma(y)$. We also write $P$ for the
corresponding point of $\HH_{d,N}$.
\begin{proposition}\label{prop:normal}
Under the assumptions of Lemmas~\ref{lem:slice} and~\ref{lem:form}, the smoothable component is
not normal at $P$. If $c=0$, then $h_{d,N}\geq2$ and the closure of the translates of $\sigma(Y)$
is a divisor along which $\HH_{d,N}$ fails $R_1$.
\end{proposition}
\begin{proof}
By Lemmas~\ref{lem:slice} and~\ref{lem:form} the fibre of $Z\to Y$ over $y$ has length two locally
at $z$. Here we can compute the fibre in $\CC^k$ since $Y\subset\CC^k$ is closed. Thus the map is
quasi-finite at $z$. It is dominant since $X_{\lambda\ne0}=Z\times\CC^*$. Hence $\dim Y=m$ and
\[
 \mathbb K=\CC(Y)\subset \mathbb L=\CC(Z)\subset\CC(X)=\mathbb L(\lambda),
 \qquad [\mathbb L:\mathbb K]<\infty .
\]

Suppose that $X$ is normal at $P$. Then the integral closure of $\OO_{Y,y}$ in $\mathbb L$ is
contained in $\OO_{X,P}$. The section gives a retraction of this integral closure onto
$\OO_{Y,y}$. Such a retraction is injective. Indeed, inverting all nonzero elements of $\OO_{Y,y}$
we obtain a homomorphism of fields $\mathbb L\to\mathbb K$. Here we use that integral closure
commutes with localization. Thus $\mathbb L=\mathbb K$ and $Y$ is normal at $y$.

Now $Z\to Y$ is birational and quasi-finite at $z$, with normal target near $y$.
By Zariski's main theorem it is an open immersion near $z$
\cite[Tag~05K0]{Stacks}. Indeed, in the factorization of the quasi-finite locus, take the
reduced closure of the source in the finite part. The resulting finite birational morphism is
an isomorphism by normality. This contradicts the length of the fibre. Restoring translations
preserves nonnormality.

If $c=0$, then $Y=\CC^m$ by dimension. The same application of Zariski's main theorem gives
$[\mathbb L:\mathbb K]\geq2$. The retraction argument at the generic point of the section now
shows that $X$ is nonnormal there. Restoring translations gives a locus of dimension $m+N=dN-1$.
Its generic local ring is not regular.
\end{proof}

\section{The completed local ring}\label{sec:completion}

So far we have used only the local ring of the fibre of $Z\to Y$ at $z$. To determine the
completed local ring at $P$ we have to account for the whole fibre. We will see that a bound in
degree two suffices.

Put
\[
 C=\OO_{Y,y},\qquad \aaA=\mm_{Y,y},\qquad
 G=R\otimes_{R_0}C,\qquad \nn=\aaA+G_{>0}.
\]
Localizing only in degree zero keeps the grading. We have $\OO_{X,P}=G_{\nn}$.

\begin{lemma}\label{lem:graded}
Suppose that the fibre of $Z\to Y$ has a nonzero tangent vector at $z$. Assume that
\begin{equation}\label{eq:two}
 G\text{ is generated over }C\text{ in degree one}\qquad\text{and}\qquad
 \dim_\CC G_2/\aaA G_2\leq 2.
\end{equation}
Then $G/(\lambda-1)=\OO_{Z,z}$. Writing $C'=\OO_{Z,z}$, we have
\begin{equation}\label{eq:graded}
 C\subset C',\qquad G=C+\lambda C'[\lambda]\subset C'[\lambda],
 \qquad \widehat{G_{\nn}}=\widehat C+\lambda\widehat{C'}[[\lambda]] .
\end{equation}
Moreover $C'$ is generated by two elements as a $C$-module.
\end{lemma}

\begin{proof}
The tangent vector gives a surjection
\[
 G\longrightarrow G/(\aaA,\lambda-1)
   \longrightarrow \CC[\epsilon]/(\epsilon^2).
\]
Since $\lambda$ maps to $1$, we can choose $\mu\in G_1$ mapping to $\epsilon$. Indeed, some
element of degree one must have nonzero coefficient of $\epsilon$. Subtract a multiple of
$\lambda$ and rescale. The images of $\lambda^2$ and $\lambda\mu$ are $1$ and $\epsilon$. By
\eqref{eq:two} and Nakayama's lemma
\[
 G_2=C\lambda^2+C\lambda\mu,\qquad G_1=C\lambda+C\mu .
\]
For the second equality multiply any element of $G_1$ by $\lambda$ and then cancel $\lambda$,
using that $G$ is a domain.

Put $\theta=\mu/\lambda$. Applying the first equality to $\mu^2$ gives $\theta^2\in C+C\theta$.
Thus $C[\theta]=C+C\theta$ and
\[
 G=C+\lambda C[\theta][\lambda].
\]
Here $\lambda$ is transcendental over $C[\theta]$, since $\theta$ has degree zero in
$G[\lambda^{-1}]$ and the powers of $\lambda$ have distinct degrees. Inverting $\lambda$ and then
setting it equal to $1$ gives $G/(\lambda-1)=C[\theta]$. This finite $C$-algebra is generated as a
module by $1$ and $\theta$. Hence its closed fibre has length at most two. The surjection to
$\CC[\epsilon]/(\epsilon^2)$ is therefore an isomorphism on this fibre. Every maximal ideal lies
over $\aaA$, so the algebra is local with closed point $z$ and equals $C'$.

Finally, consider the exact sequence of finite $C[\lambda]$-modules
\begin{equation}\label{eq:sequence}
 0\longrightarrow G\longrightarrow C'[\lambda]
   \longrightarrow C'/C\longrightarrow0,\qquad
   h\longmapsto h(0)\bmod C .
\end{equation}
Since $\mu^2\in\lambda G$, the only point of the closed fibre of $\Spec G\to\Spec C$ with
$\lambda=0$ is $P$. In other words, the radical of $(\aaA,\lambda)$ in $G$ is $\nn$. In
$C'[\lambda]$ it is $(\mm_{C'},\lambda)$. Completing the sequence at $(\aaA,\lambda)$ gives the
last equality in \eqref{eq:graded}. Here $\widehat C$ embeds in $\widehat{C'}$ by exactness of
completion for finite $C$-modules.
\end{proof}

\begin{theorem}\label{thm:local}
Keep the assumptions of Proposition~\ref{prop:normal}. Suppose that $c>0$ and that \eqref{eq:two}
holds. Put $D=\CC[[z_1,\ldots,z_{dN-1},t^2]]$. Then
\begin{equation}\label{eq:model}
 \widehat{\OO}_{\HH_{d,N},P}
 \simeq D\oplus t(z_1,\ldots,z_{c+1})D\subset\CC[[z_1,\ldots,z_{dN-1},t]] .
\end{equation}
In particular
\[
 \depth\OO_{\HH_{d,N},P}=dN-c,\qquad
 \dim T_P\HH_{d,N}=dN+c+1.
\]
In the local scheme at $P$ the nonnormal locus is irreducible of codimension $c+1$. At its generic
point the local ring has depth one. Moreover $h_{d,N}=1$.
\end{theorem}

\begin{proof}
By Lemmas~\ref{lem:slice} and~\ref{lem:form} we can apply Lemma~\ref{lem:graded}. In the
coordinates of \eqref{eq:form} we have
\begin{equation}\label{eq:image}
 \widehat{C'}=T\oplus tT,\qquad
 \widehat C=T\oplus t(u_1,\ldots,u_c)T,\qquad
 T=\CC[[u_1,\ldots,u_{m-1},t^2]] .
\end{equation}
Indeed, $Z$ is smooth at $z$ and $\widehat C\hookrightarrow\widehat{C'}$. Since $Y$ is closed in
$\CC^k$, the image of $\widehat C$ is exactly the image of the substitution \eqref{eq:form}. Every
series even in $t$ occurs. The odd part is a sum of the $tu_i$, $1\leq i\leq c$, with coefficients
in $T$.

It follows from \eqref{eq:graded} that
\[
 \widehat{\OO}_{X,P}
 =T[[\lambda]]\oplus t(u_1,\ldots,u_c,\lambda)T[[\lambda]] .
\]
In particular the extra generator $t\lambda$ comes from the common rescaling of the points.
Restoring the $N$ translation variables and renaming the parameters gives \eqref{eq:model}.

Write $I=(z_1,\ldots,z_{c+1})D$ and $\mathfrak q=\mm_D$. Since $D/I$ is regular of dimension
$dN-c-1$, the sequence $0\to I\to D\to D/I\to0$ gives $\depth_D I=dN-c$. This is the depth of
$D\oplus tI$, as the radical of the extended ideal $\mathfrak q$ is its maximal ideal. The
cotangent space is
\[
 \mathfrak q/\mathfrak q^2\oplus t(I/\mathfrak qI),
\]
since $t^2I^2\subset\mathfrak q^2$. Both depth and embedding dimension are preserved by completion.

It remains to locate the failure of $S_2$. Put $M=C'/C$. It is generated by the class of $\theta$,
so $M\simeq C/\mathfrak b$ for an ideal $\mathfrak b\subset C$. By \eqref{eq:image},
\[
 \widehat{C/\mathfrak b}\simeq T/(u_1,\ldots,u_c).
\]
Indeed $\widehat M$ is generated by the class of $t$, and $\widehat C$ acts on it by taking the
even part modulo $(u_1,\ldots,u_c)$. Hence $\mathfrak b$ is prime and $\dim C/\mathfrak b=m-c$. As
$c>0$, $M$ is torsion. Thus $C$ and $C'$ have the same fraction field, proving $h_{d,N}=1$.

The normalization of $G$ is $C'[\lambda]$. It is regular, finite over $G$ and agrees with $G$
after inverting $\lambda$. By \eqref{eq:sequence} the quotient is $M$, on which $G$ acts through
$C$. Thus the nonnormal locus is defined by the prime
\[
 \mathfrak p=\mathfrak b+G_{>0},\qquad
 \operatorname{ht}\mathfrak p=(m+1)-(m-c)=c+1.
\]
Here we used the dimension formula at the closed point $P$.

Finally reduce \eqref{eq:graded} modulo $\lambda G$. We obtain
\[
 G/\lambda G=C\oplus\lambda(C'/C),
\]
where the second summand has square zero. The class of $\mu=\lambda\theta$ has annihilator
precisely $\mathfrak p$. Thus $(G/\lambda G)_{\mathfrak p}$ has depth zero. Since $\lambda$ is a
nonzerodivisor, $\depth G_{\mathfrak p}=1$. Restoring translations preserves the normalization and
codimension. At the generic point of the product with the nonnormal locus the depth is unchanged
by the flat local depth formula, since the fibre is a field.
\end{proof}

\section{How to check the assumptions}\label{sec:syz}
\subsection{Linear syzygies of the homogeneous ideal}

It remains to check \eqref{eq:two}. For this we do not need equations of the smoothable component.
We can work with the centered chart of the whole Hilbert scheme, as both conditions pass to a
graded quotient. Denote by $\mathcal R(y)$ the coordinate ring of its fibre with prescribed
degree-zero coefficients $y$. In this section the ground field $\Bbbk$ is arbitrary, with $d$
invertible in $\Bbbk$, and $A=\Bbbk[x_1,\ldots,x_N]$.

Write $V=\langle w_q\mid q\in\D\rangle\subset A_s$, with $w_q$ as in \eqref{eq:limit}. Consider the multiplication map
\[
 F\colon (A_1)^{\D}\longrightarrow A_{s+1},\qquad
 (\ell_q)_{q\in\D}\longmapsto\sum_{q\in\D}\ell_qw_q .
\]
Assume that $F$ is surjective, i.e.\ the $w_q$ generate $I_y$. Put $K=\ker F$.

Before removing translations, write the reductions of the $w_q$ as
\begin{equation}\label{eq:lower}
 w_q=h_q^{(1)}+\cdots+h_q^{(s)},\qquad h_q^{(j)}\in A_{s-j}.
\end{equation}
The coefficients of $h_q^{(j)}$ have weight $j$ for the scalar action. They generate the
coordinate ring of the fibre. Indeed, any monomial of degree $s+1$ can be written as $\sum\ell_q
w_q$. Substitution gives a polynomial of degree at most $s$, which we can reduce once more using
\eqref{eq:lower}.

Put $h=h^{(1)}$. For each linear syzygy $\ell\in K$ substitute \eqref{eq:lower} in
$\sum_q\ell_qw_q=0$. The part of degree $s$ in the variables $x_i$ must belong to $V$. Thus
\begin{equation}\label{eq:linear}
 T_1h=0,\qquad
 T_1\colon (A_{s-1})^\D\to\Hom(K,A_s/V),\qquad
 (T_1h)(\ell)=\sum_q\ell_qh_q\bmod V .
\end{equation}
For $h\in\ker T_1$ define the scalars $a_q(h,\ell)$ by the equality
\[
 \sum_q\ell_qh_q=\sum_q a_q(h,\ell) w_q .
\]
They are bilinear in $h$ and $\ell$. Reduce the right hand side by \eqref{eq:lower} and compare
terms of each degree. For $2\leq j\leq s$ we get
\begin{equation}\label{eq:all}
 (T_jh^{(j)})(\ell)+\sum_q a_q(h,\ell)h_q^{(j-1)}=0,
 \qquad (T_j h^{(j)})(\ell)=\sum_q\ell_q h_q^{(j)}\in A_{s+1-j}.
\end{equation}
In particular the first of these equations is
\begin{equation}\label{eq:quadratic}
 T_2h^{(2)}+Q(h)=0,\qquad Q(h)(\ell)=\sum_q a_q(h,\ell)h_q .
\end{equation}
All these identities hold in families, since we have only compared coefficients in the basis $W$.

Translation by $b'\in\Bbbk^N$ changes $h$ by $(\partial_{b'}w_q)_q$, as is seen by replacing $x$
by $x-b'$ in \eqref{eq:lower}. Differentiating a syzygy shows that these vectors belong to $\ker
T_1$. They span a space of dimension $N$. Indeed, if $\partial_{b'}w_q=0$ for all $q$, the
derivation $\partial_{b'}$ descends to $A/I_y$. Its commutator with multiplication by $x_i$ is
$b'_i\Id$. Taking traces gives $db'_i=0$.

Choose a complement $U$ to this subspace in $\ker T_1$ and put $e=\dim U$. Each translation orbit
meets $h\in U$ exactly once. The required translation depends linearly on $h$, so this slice is
isomorphic to the centered slice, compatibly with the grading. Denote by $\overline Q$ the
composite of $Q|_U$ with the projection onto $\operatorname{coker} T_2$. By the rank of $\overline
Q$ we mean the dimension of the space spanned by its coordinate quadrics.

\begin{lemma}\label{lem:checks}
If $F$ is surjective and $T_2$ is injective, then $\mathcal R(y)$ is generated in degree one and
\begin{equation}\label{eq:bound}
 \dim_{\Bbbk}\mathcal R(y)_2\leq
 \binom{e+1}2-\rk\overline Q .
\end{equation}
\end{lemma}
\begin{proof}
All the maps $T_j$, $2\leq j\leq s$, are injective. Indeed, multiplying a relation in its kernel
by a fixed monomial of degree $j-2$ gives one in the kernel of $T_2$. Applying left inverses in
\eqref{eq:all} expresses successively all $h^{(j)}$ in terms of $h$. This proves generation in
degree one.

We are left with at most $e$ generators. By \eqref{eq:quadratic} the coordinate quadrics of
$\overline Q$ vanish on our fibre. This proves \eqref{eq:bound}.
\end{proof}

\subsection{Passing to characteristic zero}

We explain why the same calculation which gives the formal coordinates of Lemma~\ref{lem:form}
also allows us to find the required configuration in characteristic zero. Let $p$ be an odd prime
not dividing $d$. Take a configuration $\xi$ on the slice \eqref{eq:slice} over $\FF_p$ with $\det
B\ne0$. Let $J(\xi)$ be the Jacobian of \eqref{eq:f} in the $m$ free coordinates, and write
$K_v=dJ_\xi(v)$. For a nonzero vector $v$ we consider the conditions
\begin{equation}\label{eq:jettest}
 \ker J(\xi)=\langle v\rangle,\qquad
 \rk L=c+1,\qquad L(v)\ne0,
\end{equation}
where $L$ is the composition of $K_v$ with the projection modulo $\im J(\xi)$.

\begin{lemma}\label{lem:lift}
Assume that \eqref{eq:jettest} holds over $\FF_p$ and that a chosen coefficient $\lambda$ of
weight one is nonzero after centering. There is a complex configuration with the same properties.
If moreover $\mathcal R(y)$ is generated in degree one and $\dim_{\FF_p}\mathcal R(y)_2\leq2$ for
$y=f(\xi)$, we may choose the complex configuration so that \eqref{eq:two} holds.
\end{lemma}
\begin{proof}
Consider over $\ZZ[1/d]$ the $k$ equations
\[
 J(\xi)v=0
\]
in the pair $(\xi,v)$, with $\det B\ne0$ and $v\ne0$. Their Jacobian is $[\,K_v\mid J(\xi)\,]$. By
\eqref{eq:jettest} it has rank $k$ at our point. Thus the scheme of solutions is smooth over
$\ZZ[1/d]$ near this point. On this scheme the conditions in \eqref{eq:jettest} are open. Indeed,
we require ranks at least $m-1$, $k$ and $m$ for $J$, $[\,K_v\mid J\,]$ and $[\,J\mid K_vv\,]$,
respectively. Nonvanishing of $\lambda$ is also open.

It is important here to work on the whole Hilbert scheme. The two conditions on $\mathcal R(y)$
are open as well. To see this, write the commuting matrix and trace equations of
Section~\ref{sec:chart} over $\ZZ[1/d]$, leaving the entries of $y$ as parameters. Each graded
piece of $\mathcal R$ is a finite module over $\ZZ[1/d][y]$, since all remaining variables have
positive weights. We may therefore apply upper semicontinuity to the dimension of the second
graded piece. Generation in degree one amounts to the vanishing on the fibre of the cokernels of
\[
 \Sym^j(\mathcal R_1)\longrightarrow\mathcal R_j,\qquad 2\leq j\leq s+1,
\]
as every variable has weight at most $s+1$. This gives finitely many open conditions, which we pull back by $y=f(\xi)$.

A smooth morphism is open. Hence the resulting neighbourhood of our point meets the generic fibre
and has a complex point. At this point pass to the graded quotient defining the smoothable
component. The degree-two bound passes to the quotient. Nakayama's lemma applied to the same
cokernels over $C$ gives generation of $G$ in degree one.
\end{proof}

\section{Proof of the Main Theorem}\label{sec:data}

\subsection{Seventeen points in six variables}
For the Main Theorem we use the following seventeen points over $\FF_3$. Each word gives the six
coordinates of one point.
\[
\begin{array}{llllll}
 000000&100000&100120&221001&211110&021202\\
 102000&201110&020011&022002&202022&111001\\
 222212&121202&000012&210110&221020
\end{array}
\]

We take $W$ as in the introduction. Thus there are eleven quadrics $w_q$ in \eqref{eq:limit}. We
describe the two small calculations needed for the proof. They can be reproduced by running
\texttt{python verify.py 17}.

\smallskip
\noindent\emph{The infinitesimal motion.}
Order the monomials by degree and within each degree lexicographically by the nondecreasing list
of indices of their factors. Take the free coordinates in \eqref{eq:slice} in order, first by
point and then by coordinate. We have $\det B\ne0$. After subtracting the mean of the points, the
coefficient $\lambda$ of $x_2$ in the reduction of $x_2x_6$ equals $2$.

Put $B_1=B^{-1}E$. Differentiating $BB_1=E$ gives
\[
 dB_1=B^{-1}(dE-dB\cdot B_1).
\]
The last ten rows of each derivative, listed row by row, give a column of $J$. The $110\times95$
matrix $J$ has rank $94$. Take $v$ in its kernel with last coordinate one. To compute $K_v$ one
can use any integral representatives of $\xi$ and $v$. By Taylor expansion, two evaluations of the
Jacobian modulo $p^2$ suffice to compute
\begin{equation}\label{eq:difference}
 K_v=\frac{J(\xi+pv)-J(\xi)}p\bmod p .
\end{equation}
Multiplying $K_v$ on the left by a matrix whose rows form a basis of the left kernel of $J$ gives
a matrix of $L$. It has rank $16$ and $L(v)\ne0$.

\smallskip
\noindent\emph{One quadratic relation.}
The ranks of $F,T_1,T_2$ are $56,58,11$, respectively. In particular $F$ is surjective, $T_2$ is
injective and there are $66-56=10$ linear syzygies. After removing translations we are left with
\[
 e=11\cdot6-58-6=2
\]
parameters. By Lemma~\ref{lem:checks} it suffices to find a single nonzero quadratic relation between them.

We give the calculation. Use translations to set $h_{x_4x_5}=0$. Solving \eqref{eq:linear} leaves
the two free coefficients
\[
 \alpha=[x_5]h_{x_6^2},\qquad \beta=[x_6]h_{x_6^2},
\]
where $[x_i]$ denotes the coefficient of $x_i$. Consider the space $K_0$ of linear syzygies $\ell$
in which $x_3$ does not occur. For such a syzygy the coefficient of $x_3$ in $(T_2h^{(2)})(\ell)$
vanishes, since the $h_q^{(2)}$ are constants. Thus \eqref{eq:quadratic} gives
\[
 0=[x_3]Q(h)(\ell)=\sum_{q\in\D}a_q(h,\ell)[x_3]h_q .
\]
Solving $\sum_q\ell_qw_q=0$ with $[x_3]\ell_q=0$ gives a two-dimensional space $K_0$. The
coefficients of $x_5$ and $x_6$ in $\ell_{x_5x_6}$ are free. To evaluate the sum above, observe
that $a_q(h,\ell)$ is just the coefficient of $q$ in $\sum_{q'}\ell_{q'}h_{q'}$. Substituting the
two solutions corresponding to $(1,0)$ and $(0,1)$ gives $\beta^2$ and $0$, respectively. Thus
$\beta^2=0$, as required.

\subsection{Specialization to the monomial ideal}
For a closed point $P$ of an irreducible variety $V$ put
\[
 \delta(P)=\dim\OO_{V,P}-\depth\OO_{V,P}.
\]
This number cannot decrease under specialization in a family of closed points. Indeed, locally
embed $V$ in a smooth affine variety. By the Auslander--Buchsbaum formula $\delta(P)$ is the
projective dimension over the ambient local ring minus the codimension of $V$. The projective
dimension is upper semicontinuous by openness of the locus where a given syzygy is locally free.
We will also use that the nonnormal locus of a complex variety is closed.

\begin{proof}[Proof of the Main Theorem]
By Lemma~\ref{lem:lift} the above calculations give a configuration of seventeen complex points
satisfying the hypotheses of Theorem~\ref{thm:local} with $c=15$. Its limit $P$ has completed
local ring \eqref{eq:first}. The local ring has depth $87$ at $P$ and depth one at the generic
point of the nonnormal locus through $P$, of codimension $16$. In particular $\delta(P)=15$.

Now act on the coordinates of $\CC^6$ with weights $(0,1,2,2,2,3)$.
The ten quadratic monomials in $W$ have weight at most three. The remaining eleven have weight at
least four. Thus every coefficient $y_q^v$ in \eqref{eq:limit} is multiplied by a strictly
positive power of the parameter. The limit at zero is precisely $P_0$. Consequently $P_0$ is
nonnormal and $\delta(P_0)\geq15$. As $\dim\HH_{17,6}=102$, the depth at $P_0$ is at most $87$.
\end{proof}

\section{Other lengths and dimensions}\label{sec:consequences}

We give the data for the remaining examples. In each row take the first $d$ monomials for $W$ in
the order of Section~\ref{sec:data}. We take for $\lambda$ the entry of $B^{-1}E$ in the row of
the second monomial of degree $s-1$ and the first column, after centering.

To specify the points, start with the integer $a_0$ in the table and let
\[
 a_{i+1}=16807a_i\bmod(2^{31}-1)
\]
using least nonnegative residues. Starting with $a_1$, group the terms in blocks of $N$ and reduce
each coordinate modulo $p$. Replace the first block by zero and the first entry of the second
block by one. Omit repeated points and stop after $d$ points.

\begin{center}
\begin{tabular}{@{}rrrrrrr@{\qquad}rr@{}}
\toprule
$d$&$N$&$s$&$p$&$a_0$&$\lambda$&$c$&$e$&$\rk\overline Q$\\
\midrule
21&4&3&5&2703&4&5&10&53\\
22&4&3&5&42059&2&8&7&26\\
23&4&3&5&29808&2&9&12&76\\
\midrule
20&4&3&43&27&31&0&&\\
26&4&3&43&15&10&0&&\\
96&3&7&11&41883&10&4&&\\
300&3&11&43&53&11&0&&\\
347&3&11&43&38&23&0&&\\
\bottomrule
\end{tabular}
\end{center}

In each row $\det B\ne0$ and \eqref{eq:jettest} holds with $v_m=1$. For the first three rows $F$
is surjective and $T_2$ is injective. To compute $\rk\overline Q$ choose a complement to the
translations in $\ker T_1$. Expand $Q$ on this complement and append to $T_2$ one column for each
quadratic monomial. The increase in rank is $\rk\overline Q$. In each of the first three rows
\[
 \binom{e+1}{2}-\rk\overline Q=2.
\]
The command \texttt{python verify.py} checks all nine examples.

\begin{corollary}\label{cor:examples}
For every row of the table there is a homogeneous ideal $I_y$ as in \eqref{eq:limit} at which
$\HH_{d,N}$ is not normal. For the first three rows the completed local ring is given by
\eqref{eq:model}, the depths are $79,80,83$, respectively, and $h_{d,N}=1$. For each of the four
rows with $c=0$ we have $h_{d,N}\geq2$ and $\HH_{d,N}$ fails $R_1$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:lift} and Proposition~\ref{prop:normal} in all rows. For the first three rows
Lemma~\ref{lem:checks} gives the bound needed for Theorem~\ref{thm:local}.
\end{proof}

\begin{example}
Let $d=20$ and $N=4$. For twenty general points there are fifteen independent equations of degree
at most three. Their highest degree parts span a $15$-plane in the $20$-dimensional space of
cubics. The Grassmannian and the space of unordered configurations modulo translation and common
rescaling both have dimension $75$. Here $Y$ is the whole affine chart of the Grassmannian. Since
we work in characteristic zero, the general fibre has $h_{20,4}\geq2$ distinct points. Thus
$h_{20}\geq2$ in the notation of \cite[Problem~1.2]{Ercan}. The divisor in
Proposition~\ref{prop:normal} consists generically of translates of homogeneous schemes with
Hilbert function $(1,4,10,5)$.
\end{example}

In each row we may specialize to the monomial ideal with basis $W$. Indeed, put $M=s+1$ and give
$x_i$ weight $M^{N-1}-M^{N-i}$. In degree $s$ the weights strictly increase in our chosen order,
by comparison of the exponents as digits in base $M$. Hence all coefficients $y_q^v$ tend to zero.
This gives a nonnormal monomial point in every case, with $\delta\geq c$ in the first three rows.

\begin{proof}[Proof of Theorem~\ref{thm:ranges}]
We recall two ways of passing to larger Hilbert schemes. Where the projection
$\CC^{N+j}\to\CC^N$ embeds the subscheme, it is the graph of $j$ elements of the quotient
algebra of its image. This gives a vector bundle of rank $dj$ over $\Hilb_d(\CC^N)$, also in
families. It restricts to the smoothable components since the graph is reduced exactly when
its image is.

Taking unions of schemes with disjoint supports gives an \'etale map from an open subset of
a product of Hilbert schemes. Indeed, the idempotents of the disjoint union lift uniquely in
an infinitesimal deformation. The inverse image of the smoothable component is reduced by
\'etaleness and contains the distinct-point locus as a dense open subset by openness. It is
therefore the corresponding open subset of the product of the smoothable components.

Both operations preserve nonnormality. Indeed, normality ascends under smooth maps and
descends under faithfully flat local maps. To preserve failure of $R_1$ or $S_2$ when adding
coordinates or simple points, take the generic point of the added smooth factor over a point
witnessing the failure. The flat local map has a field as fibre, so height, depth and
regularity are unchanged. The same holds for the \'etale union map. Thus the examples of
lengths $17,20,21,96$ and $300$ give all three rows.

Finally take $\lfloor d/17\rfloor$ disjoint translates of the scheme at $P$ in $\CC^6$
and add simple points to reach length $d$. At a product of closed points the numbers $\delta$
add by the flat local depth formula. Thus our point is nonnormal with
$\delta=15\lfloor d/17\rfloor$. The classes of $1,x_1,\ldots,x_6$ are independent already on
the first piece. Complete them to a basis by choosing graph coordinates $x_7,\ldots,x_{d-1}$.
Now all coefficients in the reductions of quadrics have positive weight under scalar dilation.
The limit is defined by $(x_1,\ldots,x_{d-1})^2$, so both assertions follow by specialization.
\end{proof}

\appendix

\section{The example of length nine}\label{sec:lee}

We explain the problem with the proof of \cite[Theorem~A]{Lee}. This section is independent of our
examples. In the chart with basis $1,x_1,\ldots,x_8$ let $p_{r,ij}$ denote the coefficient of
$x_r$ in the reduction of $x_ix_j$. In the proof of Lemma~19 in \cite[arXiv version]{Lee}, the
proposed generators are determinants of size $90$ of a $90\times115$ matrix. Its entries are zero
or, up to sign, among the $45$ coefficients
\[
 p_{r,ij},\qquad 1\leq r\leq3,\quad 4\leq i\leq j\leq8 .
\]
These coefficients are unchanged by translations. Arrange them as three symmetric $5\times5$
matrices $U,V,W$, one for each $r$.

\begin{proposition}\label{prop:lee}
All relations among these $45$ coefficients on $\HH_{9,8}$ are generated by the Pfaffians of size $14$ of
\[
 \Phi=\begin{pmatrix}
 0&U&V\\ -U&0&W\\ -V&-W&0
 \end{pmatrix}.
\]
In particular every such relation of degree $90$ is generated by relations of degree seven.
\end{proposition}

\begin{proof}
Take nine general points and project them to their last five coordinates. Regard each $x_i$ as a
column of nine values. Evaluation of quadrics in the last five variables gives a map
\[
 \Sym^2\langle x_4,\ldots,x_8\rangle\longrightarrow
 \CC^9/\langle 1,x_4,\ldots,x_8\rangle .
\]
It is surjective for general points. In the basis given by the classes of $x_1,x_2,x_3$ its three
coordinate forms are exactly $U,V,W$. Conversely, keeping the projected points fixed, any basis of
the quotient can be obtained by choosing the first three columns.

The kernel consists of the quadrics in the homogeneous limit of the projected configuration. The
limits of general configurations are dense in the locus of smoothable homogeneous ideals with
Hilbert function $(1,5,3)$. Indeed, on each chart of Section~\ref{sec:chart} the limit map is a
retraction and the distinct-point locus is dense. Therefore the closure of the triples we obtain
is the closure of the ordered bases of the three-dimensional spaces of forms dual to these
quotients. Here one can choose bases locally on the Grassmannian.

By Erman and Velasco \cite[Theorems~1.2 and~1.4, Corollary~5.6]{EV}, on the open set of
independent triples this is precisely the locus $\rk\Phi\leq12$, and it is irreducible of
codimension three. The codimension statement passes from the Grassmannian to ordered bases since
this is a locally trivial bundle with fibre $\GL(3)$.

It remains to check the scheme structure. Let $J$ be the ideal of the Pfaffians of size $14$.
Dependent triples have codimension $(3-2)(15-2)=13$ in the affine space of triples. Thus $J$ has
height three. By the Buchsbaum--Eisenbud theorem on Pfaffian ideals \cite{BE}, the quotient by $J$
is Cohen--Macaulay and $J$ is unmixed. Consequently it has just one minimal prime, since every
component meets the open set of independent triples.

It suffices to check reducedness at one point of this open set. Take $U$ to be the identity and
$V$ diagonal with distinct entries. Splitting off the invertible skew block of size ten by
simultaneous row and column operations leaves the skew matrix $WV-VW$. On this slice the Pfaffians
of size $14$ therefore generate the Pfaffians of size four of $WV-VW$. As $W$ varies, the map to
skew matrices is surjective, since the off-diagonal entries are multiplied by nonzero differences
of eigenvalues. At a matrix of rank two the latter Pfaffians have three independent differentials.
Indeed, splitting off an invertible block of size two leaves the three entries above the diagonal
of a skew matrix of size three. One can take $W$ with just one nonzero symmetric pair of
off-diagonal entries. Thus the original Pfaffians have Jacobian rank three there. This proves that
$J$ is generically reduced and hence prime.
\end{proof}

It follows that any of the proposed determinants which vanishes on the smoothable component
belongs to the ideal generated by the degree-seven relations on that component. It cannot be a
minimal generator. The same holds for all its linear changes of coordinates. Thus the lower bound
on regularity used in the proof of \cite[Theorem~A]{Lee} does not follow from these determinants.
This leaves open the Cohen--Macaulay question at that point.

\bibliographystyle{plain}
\bibliography{smoothable}
\end{document}